\documentclass[11pt]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,indentfirst,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\lcm}{\operatorname{lcm}}
\title{Factorial denominators of rank-two scattering coefficients}
\author{Qiyue Tang}
\date{October 28, 2026}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
For the universal rank-two scattering coefficient $\tau(i,j)$, we prove that
$\max(i,j)!\,\tau(i,j)$ has integer coefficients in the independent
parameters $b,c,g$ for every $i,j>0$.
This proves the factorial-denominator conjecture of Elgin, Reading,
and Stella (Conjecture~4).
\end{abstract}

\begingroup\color{blue}
\section*{AI use and scholarly credit}
The results were obtained within a three-hour Codex session using
GPT-6-Astra at high reasoning effort. The arguments and exposition
were subsequently reviewed and revised in Codex using the built-in
mathematical writing skill. The manuscript passed an AI review using Rethlas-OSV~\cite{Rethlas,RethlasOSV,OSVerify}.

By posting this manuscript on this platform, I do not seek to assert ownership of the results or claim priority. I welcome anyone interested in preparing a finished account or checking the arguments; the eventual scholarly credit should go to those who undertake that work.
\par\endgroup

\section{Introduction}

Cluster algebras, introduced by Fomin and Zelevinsky \cite{FZ},
organize families of generators by repeated mutation. Scattering
diagrams encode compatible changes of coordinates by automorphisms
attached to walls in a real vector space. Consistency means that the
ordered composition along a closed path, avoiding wall intersections,
is the identity. The constructions of Kontsevich--Soibelman \cite{KS}
and Gross--Siebert \cite{GS} established this wall-crossing framework.
Gross--Hacking--Keel--Kontsevich \cite{GHKK} used cluster scattering
diagrams and broken lines to construct theta functions and canonical
bases for cluster varieties under their stated hypotheses.

In rank two, walls are rays or lines in a plane. Two initial wall
functions determine the outgoing wall functions by consistency.
Their coefficients are accessible to computation, but even in this
case there are generally infinitely many walls and coefficients.
The tropical vertex construction of Gross--Pandharipande--Siebert
\cite{GPS} relates such factorizations to enumerative geometry.
Gross--Pandharipande \cite{GP} connected the same rank-two
factorizations with quiver representations. These interpretations express wall coefficients through invariants
of moduli spaces.

Elgin, Reading, and Stella \cite{ERS}, in a preprint first posted in
April 2024, proposed eighteen conjectures about rank-two cluster
scattering coefficients. Their parameters $b,c$ are positive integers
specifying the two off-diagonal entries of the rank-two exchange data.
For a monomial indexed by positive integers $i,j$, the primitive
normalization introduces the integer
$g=\gcd(ib,jc)/\gcd(i,j)$. They sought polynomial formulas
$\tau(i,j)$ in the three parameters, together with degree,
divisibility, symmetry, and positivity properties. Their
Conjecture~4 asks that multiplication by $\max(i,j)!$ make every
coefficient of this polynomial integral. Thus it bounds the
denominators of the universal polynomial, before the parameters
are specialized to integers.

Akagi \cite{AkagiFirst} developed explicit dilogarithm computations
and structural formulas for rank-two scattering diagrams. In subsequent
work \cite{Akagi}, he proved several of the polynomiality and
structural conjectures of Elgin--Reading--Stella and obtained partial
results on others. The proof of Conjecture~11 recorded in
\cite[Proposition~4.3]{Akagi} is credited there to Burcroff, Lee,
and Mou; see \cite[Remark~1.4]{Akagi}.

Burcroff, Lee, and Mou introduced tight gradings in \cite{BLMAnn,BLM}.
These are nonnegative integer assignments to edges of maximal Dyck
paths satisfying compatibility conditions. Their formulas express
rank-two wall functions as positive sums and connect them to Euler
characteristics of quiver moduli and relative Gromov--Witten
invariants. They also prove positivity results for generalized cluster
scattering diagrams in higher rank. Burcroff, Lee, Mou, Musiker, and Reineke \cite{BLMMR} subsequently
combined this approach with quiver moduli.

Their Theorem~1.4 proves Conjectures~1--3, 5--10, and 14--18 of Elgin--Reading--Stella.
Their Remark~1.5 lists Conjectures~4, 12, and 13 as remaining open.
The polynomiality theorem \cite[Theorem~1.2]{BLMMR} provides the
universal coefficients to which the factorial-denominator question
applies. We prove Conjecture~4 for every pair $i,j>0$.

Our proof uses the change of lattice in \cite[Proposition~2.5]{BLMMR}
and the abelian wall-crossing formula of Mozgovoy--Reineke
\cite[Theorem~8.3]{MR}. The latter expands a wall Hamiltonian as a sum
over weighted bipartite quivers. Its geometric interpretation
\cite[Theorem~6.5]{MR} replaces each abelian invariant by the Euler
characteristic of a moduli space for a small generic deformation.
The expansion has denominators from vertex weights and permutations
of equal-weight vertices. We choose a deformation retaining the
permutations on the side of smaller total weight. The stabilizers of
stable trees consist of permutations of leaves with a common neighbor.
Semistability bounds the total weight of these leaves by the weight
of that neighbor. This clears their denominators with factorials on
the larger side. A set-partition count then passes from Hamiltonians
to wall functions.

We first define the coefficients algebraically. Let $b,c$ be independent
indeterminates and work in the formal power series ring
$\Q[b,c][\![x,y]\!]$, completed by total degree in $x,y$.
For nonnegative integers $u,v,r,s$, set
\begin{equation}\label{eq:poisson}
 \{x^uy^v,x^ry^s\}=(us-vr)x^{u+r}y^{v+s},
\end{equation}
and extend this bracket linearly and continuously. A series $H$ with
zero constant term defines the derivation $D_H=\{H,-\}$.
Its exponential $\exp(D_H)=\sum_{n\geq0}D_H^n/n!$ is well defined
because $D_H$ raises total degree. Put
\begin{equation}\label{eq:axes}
 H_x=c\sum_{a\geq1}\frac{(-1)^{a-1}}{a^2}x^a,
 \qquad
 H_y=b\sum_{s\geq1}\frac{(-1)^{s-1}}{s^2}y^s .
\end{equation}
These flows act respectively by
\[
 (x,y)\longmapsto(x,y(1+x)^c),
 \qquad
 (x,y)\longmapsto(x(1+y)^{-b},y).
\]
Composition of automorphisms is read from right to left.

For relatively prime positive integers $d,e$, let $t=x^dy^e$.
The ordered factorization
\begin{equation}\label{eq:factorization}
 \exp(D_{H_x})\exp(D_{H_y})
 =
 \exp(D_{H_y})
 \left(\prod_{\substack{d,e>0\\\gcd(d,e)=1}}^{e/d\ \mathrm{decreasing}}
       \exp\!\left(D_{\sum_{r\geq1}H_{rd,re}t^r}\right)\right)
 \exp(D_{H_x})
\end{equation}
defines $H_{i,j}\in\Q[b,c]$ for $i,j>0$. The product is read in the
indicated order from left to right. Modulo terms of degree greater
than any fixed integer, it is finite. To see existence and uniqueness,
filter the Lie algebra of Hamiltonians by degree. At each successive
degree, the discrepancy between the two sides has a unique decomposition
into its monomials on primitive rays. The map $H\mapsto D_H$ is
injective on series with zero constant term: bracketing a monomial
$x^uy^v$ with $x$ and $y$ detects it unless $u=v=0$.
The discrepancy has only mixed monomials, since brackets involving
both axes have both exponents positive. Inserting the required terms corrects
that degree and changes only higher degrees. Starting at degree two
gives \eqref{eq:factorization}. Setting either $b=0$ or $c=0$ leaves
only one axis flow, so uniqueness gives
\begin{equation}\label{eq:bc}
 H_{i,j}\in bc\,\Q[b,c].
\end{equation}

Define $f_{d,e}(t)\in1+t\Q[b,c][\![t]\!]$ by requiring that the
ray factor in \eqref{eq:factorization} act as
\[
 x\longmapsto x f_{d,e}(t)^{-e},\qquad
 y\longmapsto y f_{d,e}(t)^d.
\]
The factor on this ray in \eqref{eq:factorization} fixes $t$.
Indeed, for $K=\sum_{r\geq1}H_{rd,re}t^r$, the bracket gives
$D_K(x)/x=-e\sum_{r\geq1}rH_{rd,re}t^r$ and
$D_K(y)/y=d\sum_{r\geq1}rH_{rd,re}t^r$.
Both multiplying series are fixed by $D_K$, so exponentiation gives
\begin{equation}\label{eq:log}
 \log f_{d,e}(t)=\sum_{r\geq1}rH_{rd,re}t^r.
\end{equation}
Let $g$ be a third independent indeterminate. Define
$\tau(rd,re)\in\Q[b,c,g]$ by
\begin{equation}\label{eq:tau}
 1+\sum_{r\geq1}\tau(rd,re)t^r
 =
 \exp\!\left(\frac{g}{bc}\log f_{d,e}(t)\right)
 =
 \exp\!\left(g\sum_{r\geq1}\frac{rH_{rd,re}}{bc}t^r\right).
\end{equation}
Here $\log(1+z)=\sum_{n\geq1}(-1)^{n-1}z^n/n$ and the exponential
are formal series; \eqref{eq:bc} makes the right side a series over
$\Q[b,c,g]$. Every pair of positive integers lies on exactly one
primitive ray, so this defines all $\tau(i,j)$. For a series $F$,
$[t^r]F$ denotes its coefficient of $t^r$; for a polynomial in $g$,
$[g]F$ denotes its coefficient of $g^1$, with absent coefficients
equal to zero.

For positive integer values of $b,c$, the change-of-lattice formula
\cite[Proposition~2.5]{BLMMR} identifies \eqref{eq:tau} with the cluster
wall function after the substitution
\[
 g=\gcd(db,ec)
   =\frac{\gcd(ib,jc)}{\gcd(i,j)}
 \quad\text{when }(i,j)=k(d,e),\quad k\in\Z_{>0}.
\]
The initial tropical-vertex functions are $(1+x)^c,(1+y)^b$ in that
order; this fixes the placement of $b$ and $c$.

The following uniqueness statement identifies this polynomial
extension with the universal coefficients of \cite{ERS,BLMMR}.

\begin{lemma}\label{lem:uniqueness}
Fix relatively prime positive integers $d,e$. A polynomial
$P\in\Q[b,c,g]$ that vanishes at every positive integer pair $b,c$
with $g=\gcd(db,ec)$ is zero.
\end{lemma}
\begin{proof}
Fix a positive integer $q$. For each positive integer $m$ congruent
to $1$ modulo $e$, and every integer $h\geq0$, take
$b=qm$ and $c=q(1+hdm)$. Since $\gcd(dm,e)=1$ and
$\gcd(dm,1+hdm)=1$, these choices have
$\gcd(db,ec)=q$. For fixed $q,m$, the polynomial
$P(qm,c,q)$ therefore vanishes at infinitely many values of $c$,
so it is identically zero as a polynomial in $c$. Each of its
coefficients, viewed as a polynomial in $b$, vanishes at the
infinitely many values $qm$ with $m\equiv1\pmod e$.
Thus $P(b,c,q)=0$. Finally, each coefficient in $b,c$ is a
polynomial in $g$ vanishing at every positive integer $q$, and
is consequently zero.
\end{proof}

\begin{theorem}\label{thm:main}
For every pair of positive integers $i,j$,
\[
 \max(i,j)!\,\tau(i,j)\in\Z[b,c,g].
\]
\end{theorem}

Section~\ref{sec:exponential} deduces the theorem from the bound for
$[g]\tau(i,j)=\gcd(i,j)H_{i,j}/(bc)$ proved in
Proposition~\ref{prop:linear}.

\section{Abelian quivers and the wall-crossing formula}\label{sec:abelian}

A partition $\lambda\vdash i$ is a finite multiset of positive integers
with sum $i$. Let $m_a$ be the number of its parts equal to $a$, and
$p=\sum_{a\geq1}m_a$ its length. For $\mu\vdash j$, write $n_s$ for
the multiplicity of $s$ and $\ell=\sum_{s\geq1}n_s$ for the length.
Thus $\sum_a a m_a=i$ and $\sum_s s n_s=j$.
Products indexed by positive integers include only nonzero multiplicities;
we use $0!=1$ and the empty product $1$. For example, the partition
$(2,1,1)$ has $m_1=2,m_2=1$ and length three.

Associate to $(\lambda,\mu)$ a quiver with one individually labelled
vertex for each part. Vertices from $\mu$ are sources and those from
$\lambda$ are sinks. Between a source of weight $s$ and a sink of
weight $a$ there are $as$ distinct arrows, all directed towards the
sink. A \emph{thin representation} assigns $\C$ to every vertex and a
complex scalar to every arrow. Isomorphisms rescale the bases at
vertices: multiplication by a nonzero scalar at a vertex multiplies
each incoming arrow scalar and divides each outgoing arrow scalar
by that value. A common rescaling at every vertex acts trivially.

We describe stability for any such weighted bipartite quiver.
Write $L$ for its source set, $R$ for its sink set, and $w_v>0$ for
the integer weight of a vertex $v$. Set
\[
 A=\sum_{l\in L}w_l,\qquad B=\sum_{r\in R}w_r,\qquad
 \theta_l=Bw_l,\quad \theta_r=-Aw_r.
\]
For a dimension vector $\alpha=(\alpha_v)_{v\in L\sqcup R}$
with nonnegative integer entries, define
\[
 A_\alpha=\sum_{l\in L}w_l\alpha_l,\qquad
 B_\alpha=\sum_{r\in R}w_r\alpha_r,\qquad
 \theta(\alpha)=BA_\alpha-AB_\alpha.
\]
The slope of a nonzero such vector is
\begin{equation}\label{eq:slope}
 \mu_\theta(\alpha)=\frac{\theta(\alpha)}{A_\alpha+B_\alpha}.
\end{equation}
The denominator is positive. For a vertex subset $U$, its indicator
dimension vector has entry one on $U$ and zero elsewhere; write
$\theta(U)$ and $\mu_\theta(U)$ for its parameter and, when $U\ne\varnothing$,
its slope. The full thin dimension has parameter and slope zero.
A thin representation is $\theta$-stable if every nonzero proper
subrepresentation has negative parameter, and $\theta$-semistable
if every such parameter is nonpositive.

For the quiver of $(\lambda,\mu)$, these definitions use $A=j,B=i$.
Choose a sufficiently small rational deformation of the vertex
parameters. For rational parameters $\theta'_v$ with
$\sum_v\theta'_v=0$, use
\[
 \theta'(\alpha)=\sum_v\theta'_v\alpha_v,
 \qquad
 \mu_{\theta'}(\alpha)
 =\frac{\sum_v\theta'_v\alpha_v}{\sum_v w_v\alpha_v}
 \quad(\alpha\ne0).
\]
Choose $\theta'$ close to $\theta$ so that the slopes of distinct
nonempty subsets are different and every originally strict slope
ordering is preserved.
Such deformations exist by avoidance of finitely many proper
hyperplanes, as in \cite[Lemma~6.1]{MR}. Let
$M^{\mathrm{def}}_{\lambda,\mu}$ be the geometric moduli space of
stable thin representations for this deformation, obtained by taking
the geometric quotient of the stable locus by vertex rescalings. Rational parameters
may be multiplied by a common positive denominator to give an integral
stability character; this leaves stability unchanged.
For a complex algebraic variety $X$, let $H_c^n(X,\Q)$ be its
compactly supported rational cohomology in degree $n$, and define
its compactly supported Euler characteristic by
$\chi_c(X)=\sum_{n\geq0}(-1)^n\dim_\Q H_c^n(X,\Q)$. Write
\begin{equation}\label{eq:G}
 G_{\lambda,\mu}
   =\chi_c(M^{\mathrm{def}}_{\lambda,\mu}),
\end{equation}
where the deformation satisfies the conditions just stated.

For dimension vectors $\alpha,\beta$, the antisymmetric Euler pairing
in the convention of \cite{MR} is
\begin{equation}\label{eq:skew}
 \langle\alpha,\beta\rangle
   = A_\beta B_\alpha-A_\alpha B_\beta .
\end{equation}
Equality of slopes for nonzero dimension vectors $\alpha,\beta$ gives
\[
 (A+B)(A_\alpha B_\beta-A_\beta B_\alpha)=0,
\]
so \eqref{eq:skew} vanishes on vectors of equal slope.
This is the hypothesis of \cite[Definition~3.6]{MR}.
Theorem~6.5 there identifies the abelian invariant with the
virtual motive of $M^{\mathrm{def}}_{\lambda,\mu}$.
At motivic parameter one, this is \eqref{eq:G}.
In particular, $G_{\lambda,\mu}$ is independent of the permitted
deformation; see also \cite[Remark~6.7]{MR}.

\begin{proposition}\label{prop:abelianization}
For all $i,j>0$, the Hamiltonian coefficient in
\eqref{eq:factorization} is
\begin{equation}\label{eq:abelianization}
 H_{i,j}
 =
 \sum_{\substack{\lambda\vdash i\\\mu\vdash j}}
 \frac{(-1)^{i+j-p-\ell}c^p b^\ell G_{\lambda,\mu}}
 {\displaystyle
    \prod_{a\geq1}m_a!\,a^{2m_a}
    \prod_{s\geq1}n_s!\,s^{2n_s}} .
\end{equation}
\end{proposition}
\begin{proof}
Apply \cite[Theorem~8.3, equation~(31)]{MR} to the charge lattice
$\Z^2$ with determinant pairing. Let $v$ be an indeterminate.
The quantum torus has basis elements $X^\alpha$, $\alpha\in\Z^2$,
over $\Q(v)[b,c]$, with multiplication
\[
 X^\alpha X^\beta
    =v^{\det(\alpha,\beta)}X^{\alpha+\beta},
\]
where $\det((u_1,u_2),(r_1,r_2))=u_1r_2-u_2r_1$.
We use its subalgebra on nonnegative charges, completed by total
degree; the motivic parameter is $v^2$. For each nonzero nonnegative
charge $\alpha$, let $\overline\Omega^-_\alpha$ denote its input
coefficient in the Hamiltonian of the wall-crossing identity.
The corresponding quantum exponential has exponent
$\sum_\alpha\overline\Omega^-_\alpha X^\alpha/(v-v^{-1})$,
summed along one ray. For positive integers $a,s$, take
\[
 \overline\Omega^-_{(a,0)}
   =c\frac{(-1)^{a-1}}{a^2},\qquad
 \overline\Omega^-_{(0,s)}
   =b\frac{(-1)^{s-1}}{s^2};
\]
All input coefficients on mixed charges are zero.
For a fixed total-degree truncation, the theorem is a universal
polynomial identity in finitely many initial coefficients.
We may therefore adjoin the independent indeterminates $b,c$ and make
these substitutions. Its associated quiver has
$\det((a,0),(0,s))=as$ arrows from the charge $(0,s)$ to $(a,0)$,
which is exactly the quiver defined above.

We take the classical limit on conjugation actions.
For elements $U,V$ of the quantum torus write $[U,V]=UV-VU$.
For an invertible element $S$, let $\operatorname{Ad}(S)$ denote
the conjugation $U\mapsto SUS^{-1}$.
Apply the virtual Poincar\'e polynomial to the motivic coefficients.
For nonzero nonnegative charges $\alpha,\beta$,
\begin{equation}\label{eq:classical}
 \frac{[X^\alpha,X^\beta]}{v-v^{-1}}
 =
 \frac{v^{\det(\alpha,\beta)}-v^{-\det(\alpha,\beta)}}
      {v-v^{-1}}\,X^{\alpha+\beta}
 \ \xrightarrow{v\to1}\
 \det(\alpha,\beta)X^{\alpha+\beta}.
\end{equation}
For a positive integer $n$, the quotient
$(v^n-v^{-n})/(v-v^{-1})$ is
$v^{n-1}+v^{n-3}+\cdots+v^{1-n}$ and has value $n$ at $v=1$.
For $n=0$ it is zero, and negative $n$ follow by changing the sign.
This proves the limit in \eqref{eq:classical}.

For a quantum series $H$ of positive total degree with coefficients
regular at $v=1$, write $H|_{v=1}$ for its commutative specialization,
where $X^{(u_1,u_2)}$ becomes $x^{u_1}y^{u_2}$. The identity
\[
 \operatorname{Ad}\exp\!\left(\frac{H}{v-v^{-1}}\right)
 =\sum_{n\geq0}\frac{1}{n!}
   \left(\frac{[H,-]}{v-v^{-1}}\right)^n
\]
has only finitely many contributing terms in each total degree.
Equation~\eqref{eq:classical} makes each term regular at $v=1$;
specializing gives $\exp(D_{H|_{v=1}})$.

Theorem~6.5 and Corollary~6.6 of \cite{MR}, with
\eqref{eq:skew}, make the output abelian invariants Laurent
polynomials in $v$, whose values at one are
$G_{\lambda,\mu}$. In the original charge coordinates $(u_1,u_2)$
(sink weight, source weight), take the central charge
$Z(u_1,u_2)=j u_1-i u_2+\sqrt{-1}(u_1+u_2)$.
For a nonzero nonnegative charge, its slope is
$-\operatorname{Re}Z/\operatorname{Im}Z
=(i u_2-j u_1)/(u_1+u_2)$. The map from vertex dimensions to
charges is $\alpha\mapsto(B_\alpha,A_\alpha)$, which gives
\eqref{eq:slope}. The two basis charges have slopes $-j<i$,
so this is the chamber $c_+$ of \cite[\S8]{MR}.
Its clockwise order is decreasing $u_2/u_1$, with the vertical
axis first. The reverse, axis-only order is therefore the left
side of \eqref{eq:factorization}. Thus the ordered quantum identity
specializes to \eqref{eq:factorization}, whose coefficients are unique.
Equation~(31) of \cite{MR} has one multiplicity factorial for
each distinct input charge. Grouping its nonzero inputs into
partitions gives the factors $m_a!,n_s!$, while the axis
coefficients contribute $a^{2m_a},s^{2n_s}$.
Their signs multiply to $(-1)^{i+j-p-\ell}$, and their parameter
powers to $c^pb^\ell$. This is \eqref{eq:abelianization}.
\end{proof}

\section{Stable supports and a symmetric deformation}\label{sec:trees}

A \emph{support} of a thin representation is the set of arrows
whose scalars are nonzero. A subset of vertices defines a
subrepresentation precisely when it is closed under all arrows
in the support: an arrow with source in the subset must also have
its target there. Stability therefore depends only on the support.
A tree will mean a connected undirected graph with no cycles.
A spanning tree contains every vertex, and a leaf is a vertex of
degree one. For a tree $T$, write $E(T)$ for its edge set and $\deg_T(v)$
for the number of edges incident to a vertex $v$.

\begin{lemma}\label{lem:trees}
For any permitted generic deformation, $G_{\lambda,\mu}$ is the
number of stable spanning-tree supports, with distinct parallel
arrows counted separately. Equivalently,
\begin{equation}\label{eq:treecount}
 G_{\lambda,\mu}
   =\sum_{T\ \mathrm{stable}}\prod_v w_v^{\deg_T(v)},
\end{equation}
where the sum is over stable spanning trees in the underlying
simple complete bipartite graph.
\end{lemma}
\begin{proof}
Every stable support is connected. Otherwise each connected
component is a nonzero proper subrepresentation and hence has
strictly negative parameter. Summing over components would
contradict total parameter zero.

Fix a connected support with $V$ vertices and $E$ arrows.
Its nonzero arrow scalars form $(\C^*)^E$.
Choose one spanning tree in the support and a base vertex.
Successive vertex rescalings, starting at that vertex, normalize
all its tree scalars to one. The common scalar at all vertices
acts trivially, and no other rescaling preserves the normalized
tree scalars. Thus the geometric quotient of this support
stratum is $(\C^*)^{E-V+1}$. The finitely many support strata
are locally closed and partition the stable moduli space.

Euler characteristic is additive over such strata, and
$\chi_c((\C^*)^n)=0$ for $n>0$, whereas it is one for $n=0$.
Only spanning trees contribute. For an underlying simple
bipartite tree $T$, each edge $lr$ admits $w_lw_r$ choices of
a parallel arrow; all have the same closed vertex subsets.
The number of resulting supports is
\[
 \prod_{lr\in E(T)}w_lw_r
   =\prod_v w_v^{\deg_T(v)}.\qedhere
\]
\end{proof}

For the denominator estimate we orient the smaller total-weight
side as the sources, so that $A\leq B$. If the original orientation
is opposite, dualize every representation and reverse all arrows,
and replace $\theta$ by $-\theta$. A subrepresentation of the dual
corresponds to the dual of a quotient of the original representation.
Write $\dim M$ for the vector of dimensions at the vertices and
$M^*$ for the representation obtained by dualizing its vector spaces
and arrow maps. If $U$ is a subrepresentation of $M$,
then $(M/U)^*$ is a subrepresentation of $M^*$ and
\[
 (-\theta)(\dim (M/U)^*)
 =-\theta(\dim M-\dim U)=\theta(\dim U).
\]
Every subrepresentation of $M^*$ arises this way, so both stability
inequalities are preserved. This duality induces an
isomorphism of the corresponding moduli spaces, and hence preserves
$G_{\lambda,\mu}$. After this operation the parameters again have
the form $\theta_l=Bw_l,\theta_r=-Aw_r$.

\begin{lemma}\label{lem:deformation}
When $A\leq B$, the invariant $G_{\lambda,\mu}$ can be computed
by a set of stable trees that is invariant under permutations
of equal-weight source vertices. Every tree in this set is
semistable for the original parameter $\theta$.
\end{lemma}
\begin{proof}
Choose small rational numbers $\varepsilon_r$, one for each
sink $r$, and first deform the parameters by
\begin{equation}\label{eq:deform}
 \delta\theta_r=\varepsilon_r,\qquad
 \delta\theta_l=-\frac{w_l}{A}\sum_{r\in R}\varepsilon_r.
\end{equation}
Their total change is zero, and equal-weight sources receive
equal changes. For a vertex subset $U$, set
$A_U=\sum_{l\in U\cap L}w_l$. Then
\begin{equation}\label{eq:subsetdeform}
 \delta\theta(U)
   =\sum_{r\in U\cap R}\varepsilon_r
    -\frac{A_U}{A}\sum_{r\in R}\varepsilon_r.
\end{equation}
For every nonempty proper $U$, this linear form is nonzero.
If $U\cap R=\varnothing$, identically zero would imply $A_U=0$
and hence $U=\varnothing$. If $U\cap R=R$, it would imply
$A_U=A$ and hence $U=L\sqcup R$. If $U\cap R$ is nonempty
and proper, its coefficients take the two distinct values
$1-A_U/A$ and $-A_U/A$, so cannot all vanish.

First choose a neighborhood of zero in the $\varepsilon$-space
on which the ordering of every pair of nonempty subsets with
distinct original slopes is preserved. Such a neighborhood
exists because there are finitely many pairs and their
denominators are fixed and positive. Within it, avoid the
finitely many proper hyperplanes on which an originally
zero-parameter proper subset retains parameter zero.
Rational points outside these hyperplanes exist. The resulting
first deformation has nonzero parameter on every nonempty
proper subset. Hence stability and semistability coincide for
the full thin dimension, and every stable representation is
originally semistable. Its stable supports are invariant under
the indicated source permutations.

Now make a second, smaller rational deformation within the
hyperplane of total parameter zero. Require it to preserve
every strict subset-slope comparison at the first stage, and
make the slopes of all distinct nonempty subsets different.
For a subset $U$, let $\mathbf 1_U$ have entry one on $U$ and
zero elsewhere. For distinct nonempty subsets $U,V$, equality of
their slopes is the linear equation with coefficient vector
\[
 \frac{\mathbf 1_U}{\sum_{v\in U}w_v}
 -\frac{\mathbf 1_V}{\sum_{v\in V}w_v},
\]
For nonnested subsets this vector has opposite signs on
$U\setminus V$ and $V\setminus U$. If $U\subsetneq V$, positivity
of the weights makes its entries positive on $U$ and negative on
$V\setminus U$; the other inclusion reverses the signs.
It is therefore not a constant vector, so its linear form is
nonzero on the hyperplane of total parameter zero. The slope
equalities thus define finitely many proper hyperplanes to avoid.

Every comparison of a proper subset with the full dimension
was already strict after the first deformation. It is unchanged
after the second, so the two full-dimensional stable loci
coincide. The second deformation also preserves every
originally strict subset-slope order, and therefore satisfies
all the conditions of \cite[Lemma~6.1]{MR}.
By \cite[Theorem~6.5]{MR} it computes $G_{\lambda,\mu}$.
Lemma~\ref{lem:trees} then computes that same invariant using
the tree set of the first deformation.
\end{proof}

\section{The factorial bound for Hamiltonians}\label{sec:factorial}

We keep $A\leq B$, and choose the stable tree set of
Lemma~\ref{lem:deformation}. For a sink $r$, let $L_r$ be the
set of source leaves adjacent to $r$. For a positive integer
$a$, let $m_{r,a}$ be the number of vertices in $L_r$ of weight
$a$.

\begin{lemma}\label{lem:capacity}
For every sink $r$ and every tree in this set,
\begin{equation}\label{eq:capacity}
 \sum_{a\geq1}a m_{r,a}\leq w_r.
\end{equation}
\end{lemma}
\begin{proof}
The subset $U=L_r\cup\{r\}$ is closed under all arrows of the
tree support, since each source in $L_r$ has only $r$ as a
neighbor and $r$ is a sink. If $L_r$ is nonempty and $U$
is proper, original semistability gives
\[
 B\sum_{a\geq1}a m_{r,a}-Aw_r\leq0.
\]
As $A\leq B$, this implies \eqref{eq:capacity}.
If $U$ is the full vertex set, all sources are leaves at $r$
and $R=\{r\}$, so the same bound is $A\leq B=w_r$.
If $L_r$ is empty, the left side is zero.
\end{proof}

\begin{proposition}\label{prop:linear}
For every $i,j>0$, with $k=\gcd(i,j)$ and $B=\max(i,j)$,
\begin{equation}\label{eq:linearbound}
 B!\,\frac{kH_{i,j}}{bc}\in\Z[b,c].
\end{equation}
\end{proposition}
\begin{proof}
Fix a pair of partitions in \eqref{eq:abelianization}, orient
the smaller side as the sources, and write $A=\min(i,j)$.
Let $m_a^L$ be the number of sources of weight $a$, and
$n_s^R$ the number of sinks of weight $s$.
Writing $S_n$ for the permutation group of an $n$-element set,
the source permutation group
\[
 G_L=\prod_{a\geq1}S_{m_a^L}
\]
permutes equal-weight sources and fixes every sink.
The stable underlying trees form a $G_L$-invariant set.
The weight $\prod_v w_v^{\deg_T(v)}$ is constant on each orbit.

Suppose first that a tree $T$ has at least three vertices.
A permutation in $G_L$ fixing $T$ can move a nonleaf source
only to a source with the same neighbors. Two distinct
sources with the same two distinct sink neighbors would
give a cycle of length four, impossible in a tree.
Thus every nonleaf source is fixed. The subgroup
$\Stab_{G_L}(T)$ fixing $T$ consists precisely of arbitrary permutations among
equal-weight source leaves with the same sink neighbor.
Its order is
\begin{equation}\label{eq:stabilizer}
 |\Stab_{G_L}(T)|=\prod_{r\in R}\prod_{a\geq1}m_{r,a}!.
\end{equation}

The source multiplicity factorials in
\eqref{eq:abelianization} form $|G_L|$.
By the orbit-stabilizer formula, summing one orbit and
dividing by all the multiplicity and squared-weight
factors gives
\begin{equation}\label{eq:orbit}
 \frac{\displaystyle\prod_v w_v^{\deg_T(v)-2}}
      {\displaystyle
        \left(\prod_{s\geq1}n_s^R!\right)
        \prod_{r\in R}\prod_{a\geq1}m_{r,a}!}.
\end{equation}
The common sign and monomial in $b,c$ have been left out
of this numerical expression.

Negative weight exponents in \eqref{eq:orbit} occur only
at leaves. For each nonleaf sink $r$, combine the factors
from its source-leaf neighbors and their permutations:
\[
 \prod_{a\geq1}a^{m_{r,a}}m_{r,a}!\ \mid\ w_r!.
\]
Indeed, place disjoint blocks of size $a$, one for each
such leaf, inside a set of $w_r$ elements, which is possible
by Lemma~\ref{lem:capacity}. Cyclic rotations on the blocks
and permutations of the blocks of equal size give a
faithful permutation group of order
$\prod_a a^{m_{r,a}}m_{r,a}!$.
It is a subgroup of $S_{w_r}$, so its order divides $w_r!$.

A sink leaf cannot be adjacent to a source leaf in a tree
with at least three vertices. Its only weight denominator
is therefore $w_r$, which also divides $w_r!$.
All other weight exponents in \eqref{eq:orbit} are
nonnegative. It follows that the denominator of
\eqref{eq:orbit}, in lowest terms, divides
\begin{equation}\label{eq:sinkblocks}
 \left(\prod_{s\geq1}n_s^R!\right)\prod_{r\in R}w_r!
 =
 \prod_{s\geq1}n_s^R!(s!)^{n_s^R},
 \qquad
 \prod_{s\geq1}n_s^R!(s!)^{n_s^R}\mid B!.
\end{equation}
The second divisibility follows because the quotient
counts the partitions of a labelled $B$-element set into
$n_s^R$ unordered blocks of size $s$ for each $s$.
Consequently $B!$ clears every orbit contribution from
trees with at least three vertices.

If the quiver has exactly two vertices, their weights are
$A$ and $B$. There are $AB$ stable single-arrow supports:
the only nonzero proper closed subset is the sink, whose
original parameter is strictly negative and remains so
under the deformation. The quotient of this tree count
by the squared-weight factor is $1/(AB)$.
Multiplying by $k=\gcd(A,B)$ replaces it by
\[
 \frac{k}{AB}=\frac{1}{\lcm(A,B)}.
\]
Both $A$ and $B$ divide $B!$, hence so does their least
common multiple. This handles the two-vertex term.

Each mixed-charge partition pair has $p,\ell\geq1$,
so its monomial $c^pb^\ell$ in
\eqref{eq:abelianization} is divisible by $bc$.
After division by $bc$, the orbit estimates and the
two-vertex computation show that every contribution to
$B!kH_{i,j}/(bc)$ is an integer-coefficient monomial.
There are finitely many partition pairs and tree orbits,
which proves \eqref{eq:linearbound}.
\end{proof}

\section{Exponentiation on a primitive ray}\label{sec:exponential}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix relatively prime positive integers $d,e$. For each $r\geq1$, define the polynomial
\[
 u_r=\frac{rH_{rd,re}}{bc}\in\Q[b,c].
\]
Proposition~\ref{prop:linear} gives $(r\max(d,e))!u_r\in\Z[b,c]$.
For a fixed positive integer $k$, the coefficient of $t^k$
in \eqref{eq:tau} is
\begin{equation}\label{eq:expansion}
 \tau(kd,ke)
 =
 \sum_{\substack{m_1,\ldots,m_k\geq0\\
                  \sum_{r=1}^k r m_r=k}}
 g^{\sum_{r=1}^k m_r}
 \prod_{r=1}^k\frac{u_r^{m_r}}{m_r!}.
\end{equation}
The integer $m_r$ here records the number of times the
term $u_rt^r$ is chosen in the exponential expansion.
For every tuple in this finite sum,
\begin{equation}\label{eq:expblocks}
 \frac{(k\max(d,e))!}
 {\displaystyle\prod_{r=1}^k((r\max(d,e))!)^{m_r}m_r!}
 \in\Z.
\end{equation}
This quotient counts partitions of a labelled
$k\max(d,e)$-element set into $m_r$ unordered blocks of size
$r\max(d,e)$, for $1\leq r\leq k$. The block sizes are distinct
because $\max(d,e)\geq1$.

After multiplication by $(k\max(d,e))!$, each summand of
\eqref{eq:expansion} becomes
\[
 \frac{(k\max(d,e))!}
 {\prod_{r=1}^k((r\max(d,e))!)^{m_r}m_r!}
 \,g^{\sum_{r=1}^k m_r}
 \prod_{r=1}^k\bigl((r\max(d,e))!u_r\bigr)^{m_r}.
\]
The first factor is an integer by \eqref{eq:expblocks}, and each
remaining factor belongs to $\Z[b,c,g]$. Hence
$(k\max(d,e))!\tau(kd,ke)\in\Z[b,c,g]$.
Every $(i,j)$ equals $(kd,ke)$ for such a primitive
$(d,e)$, and $k\max(d,e)=\max(i,j)$.
\end{proof}

\begin{example}
The first coefficients illustrate the normalization:
\[
 H_{1,1}=bc,\qquad
 H_{1,2}=\frac{bc(b-1)}2,\qquad
 H_{2,1}=\frac{bc(c-1)}2.
\]
For $(1,2)$, the partition $\mu=(2)$ contributes $-bc/2$.
For $\mu=(1,1)$ and $\lambda=(1)$ the only underlying
tree has both sources adjacent to the sink and contributes
$b^2c/2$. Therefore
\[
 \tau(1,1)=g,\qquad
 \tau(1,2)=\frac{g(b-1)}2,\qquad
 \tau(2,1)=\frac{g(c-1)}2.
\]
The two-vertex term at $(i,j)=(2,2)$ contributes $bc/4$
to $H_{2,2}$. The ray multiplicity $k=2$ in
\eqref{eq:log} changes its contribution to
$[g]\tau(2,2)$ to $1/2$, which is cleared by $2!$.
\end{example}

\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}